\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\Var}{Var}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Efficient unbiased entropy estimation]{Sharp moment thresholds and efficient unbiased estimators for entropy on countable alphabets}
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\hypersetup{pdftitle={Sharp moment thresholds and efficient unbiased estimators for entropy on countable alphabets},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
On a countable alphabet with $\sum p_i^\alpha\le M$ and $0<\alpha<1<M$, an unbiased entropy estimator with finite variance and finite expected sample size exists if and only if $\alpha\le1/2$. The same threshold holds for mutual information under the joint mass condition, even for known marginals in the lower bound. We determine the sharp tradeoff between a moment of the running time and a moment of the estimate, including the boundary, for entropy and nonintegral power sums. Beyond the threshold even pointwise finiteness throughout the class is impossible. A randomized return time attains the boundary and gives the optimal power of the truncation bias. Throughout the finite-variance region, including its boundary, we also give unbiased estimators that use $n+o(n)$ expected draws and attain the first-order information bound at each distribution. The result includes joint estimation of entropy and mutual information, and every countable law for nonintegral power sums of order above $3/2$.
\end{abstract}
\maketitle

\section{A moment threshold}
We observe independent draws from $p$ on a countably infinite alphabet. Auxiliary randomness is independent of the stream. An estimator consists of a stopping time $T$ and a real output $W$ measurable at $T$. Let
\[
 \mathcal P_\alpha(M)=\{p:\ \textstyle\sum_i p_i^\alpha\le M\},
 \qquad 0<\alpha<1,\quad M>1.
\]
Write $F_s(p)=\sum_i p_i^s$ for nonintegral $s>\alpha$ and $F_1(p)=-\sum_i p_i\log p_i$, omitting zero terms. For integral $s\ge2$, outside our convention, a single collision of $s$ draws estimates the power sum without bias.

\begin{theorem}\label{threshold}
Fix $1\le r<\infty$, $1<q<\infty$. The following are equivalent.
\begin{enumerate}
\item A single estimator unbiased for $F_s$ on $\mathcal P_\alpha(M)$ has $\E_p T^r+\E_p |W|^q<\infty$ at every member.
\item A single such estimator has these moments uniformly bounded.
\item One has $s-\alpha\ge r(1-1/q)$.
\end{enumerate}
The estimator in the second assertion needs only $s,r,q$ and stores one symbol and a constant number of counters.
\end{theorem}

In particular $r=1,q=2$ gives the square-root summability threshold for entropy. For $s=3/4$ the corresponding threshold is $\alpha=1/4$. These statements concern one procedure working on a whole class. We prove the converse on a family where the pointwise bounds can be made uniform on an infinite subfamily.

For harmonic estimates based on the first return, see Montgomery-Smith and Sch\"urmann \cite{MS} and inverse binomial estimation \cite{VA}. Waiting for the first symbol to reappear costs infinitely many draws in expectation on every infinite support, since the mean wait is $\sum_{i:p_i>0}p_i/p_i$. We use randomized series truncation as in debiasing methods \cite{RG}. The converse uses moment matching, a standard method in fixed-sample entropy estimation \cite{WY}, inside a single infinite family so as to handle arbitrary stopping rules with only pointwise moment conditions.

\section{A randomized return time}

Set $\beta=s-1+r/q$. Under the third condition, $\beta\ge r-1+\alpha>0$. Take an independent positive integer $L$ with $\PP(L\ge j)=j^{-\beta}$ for $j\ge1$. Draw a symbol $A$ and wait at most $L$ further draws for a match. If $G$ is the first match index in the further stream, use
\begin{equation}\label{est}
 T=1+\min(L,G),\qquad W=b_0+\sum_{1\le j\le L,\ j<G}j^\beta b_j,
\end{equation}
where
\[
 \sum_{j\ge0}b_j z^j=
 \begin{cases}-\log(1-z),&s=1,\\ (1-z)^{s-1},&s\ne1.\end{cases}
\]
The recursion $b_0=1$, $b_j=(1-s/j)b_{j-1}$ applies for $s\ne1$. In either case $|b_j|\le C_s j^{-s}$ for $j\ge1$, by taking logarithms of the recursion beyond $j>2s$ and summing. Conditional on $A=i$ with $p_i=x>0$, $G$ is geometric of parameter $x$. The conditional series is absolutely integrable and has mean $\log(1/x)$ or $x^{s-1}$.

\begin{lemma}\label{cost}
Both conditional moments in Theorem~\ref{threshold} are at most
\[
 C_{s,r,q}\left(1+\sum_{j\ge1}j^{r-1-\beta}(1-x)^{j-1}\right).
\]
Their unconditional sum is at most $C_{s,r,q,\alpha}M$ under the third condition.
\end{lemma}
\begin{proof}
Tail summation for $\min(L,G)^r$ gives the displayed sum. Since $\beta-s=r/q-1$, the absolute output is bounded by $C(1+\min(L,G)^{r/q})$. Finally $r-1-\beta\le-\alpha$, and comparison with the integral of $u^{-\alpha}e^{-xu}$ bounds the sum by $C_\alpha x^{\alpha-1}$. Multiply by $x$ and sum over the first symbol.
\end{proof}

This proves sufficiency including equality. For entropy with $r=1,q=2$, $L$ has tail $1/\sqrt j$ and each successive nonmatch contributes $1/\sqrt j$. In particular $0\le W\le2\sqrt{\min(L,G)}$. Here $\E T\le 1+(1+\sqrt\pi)\sum_i\sqrt{p_i}$ by integral comparison, and $\E W^2\le4(\E T-1)$.

\section{A pointwise converse}

Put $\theta=1-1/q$. The following comparison allows stopping rules that preferentially continue after rare observations.
\begin{lemma}\label{couple}
Consider $m$ disjoint pairs of letters, each pair of total mass $t$. Within each pair split the mass in proportions $(u,1-u)$ with $u\in[1/4,3/4]$. Fix the rest of the distribution. Suppose the procedure is unbiased throughout this family with both moments bounded by $B$. For all positive integers $k,n$,
\begin{equation}\label{obstruct}
 c_{s,k} mt^s\le 2B^{1/q}
 \left(m(nt)^{k+1}+2Bn^{-r}\right)^\theta ,
 \qquad c_{s,k}>0.
\end{equation}
\end{lemma}
\begin{proof}
Take two laws of $u$ matching moments through degree $k$ whose integrals of
\[
 h_s(u)=
 \begin{cases}
 -u\log u-(1-u)\log(1-u),&s=1,\\
 u^s+(1-u)^s,&s\ne1
 \end{cases}
\]
differ by $c_{s,k}>0$. Indeed $h_s$ is nonpolynomial on this interval by analyticity in $(0,1)$ and its singular derivative of some order at zero. Interpolate at $k+1$ points and choose a further point where interpolation fails. The signed evaluation error annihilates all polynomials through degree $k$. Normalize its positive and negative parts separately.

For each prior take independent splits in the $m$ pairs. The prior means of the target differ by $c_{s,k}mt^s$, since the $-t\log t$ terms cancel for entropy. Couple the first $n$ observations at the level of pair identities and outside letters. Given these identities, the two laws of the labelled observations coincide if every pair is visited at most $k$ times, by matching the split polynomials. The probability that some pair has more visits is at most $m\binom n{k+1}t^{k+1}$. Use identical auxiliary randomness and extend the streams with their respective conditional laws. Unless this coupling fails or a stopping time exceeds $n$, the outputs agree. Markov's and H\"older's inequalities give \eqref{obstruct}.
\end{proof}

\begin{proof}[Necessity in Theorem~\ref{threshold}]
Take $t_j=2^{-j^2}$ and $m_j=\lfloor c j^{-2}t_j^{-\alpha}\rfloor$ for $j\ge1$. Use $m_j$ pairs at scale $t_j$ and one extra letter carrying the remaining mass. For sufficiently small $c>0$ the mass is positive and every choice of splits belongs to the class, since $\sum_j 2^{1-\alpha}m_j t_j^\alpha\le M-1$.

On the compact metrizable product of the split intervals, the moment sum is lower semicontinuous. Indeed $p$ varies continuously in total variation by summability of the block masses. Expectations of bounded statistics of any fixed prefix and the auxiliary randomness are continuous. Use the increasing truncations $(T\wedge n)^r+(|W|^q\wedge n)\ind_{\{T\le n\}}$. If the sum is finite everywhere, the closed sets where it is bounded by successive integers cover the product. By the Baire category theorem one contains a relatively open cylinder. Fix its finitely many restricted coordinates inside the cylinder. All splits at every sufficiently large scale remain free with a common bound $B$.

If $s-\alpha<r\theta$, choose $0<\epsilon<1$ with $s-\alpha<r(1-\epsilon)\theta$ and $k$ so large that $\epsilon(k+1)-\alpha>r(1-\epsilon)$. Apply \eqref{obstruct} with $n=\lfloor t_j^{-1+\epsilon}\rfloor$. Its left side has order $j^{-2}t_j^{s-\alpha}$ and the right side is $O(t_j^{r(1-\epsilon)\theta})$, a contradiction.
\end{proof}

\section{Information and deterministic deadlines}

\begin{corollary}\label{mi}
Under the same condition on joint cell masses, the threshold for Shannon mutual information or conditional entropy of two countably valued variables is $1-\alpha\ge r(1-1/q)$. Necessity holds on a family with both marginal laws fixed and known.
\end{corollary}
\begin{proof}
Marginalization decreases the sum of $\alpha$-powers. Apply \eqref{est} to the required entropies on the same stream, stopping at the maximum of their stopping times. For necessity replace each pair in the proof by a disjoint two-by-two block of masses
\[
 \frac t2\begin{pmatrix}u&1-u\\1-u&u\end{pmatrix}.
\]
Row and column labels are private to the block, so their masses are fixed. The contribution to joint entropy is $-t\log(t/2)+th_1(u)$, and each visit still costs one degree in the split polynomial. Reduce $c$ to allow four cells per block. The preceding proof applies to the differences of target means.
\end{proof}

\begin{theorem}\label{cap}
Under the moment condition in Theorem~\ref{threshold}, clipping $L$ at $n$ gives worst absolute bias $O(n^{-(s-\alpha)})$ with the same uniform moment bounds up to constants. For every $\epsilon>0$, any procedures using at most $n+1$ observations and having a common bounded $q$-th absolute output moment have worst absolute bias at least $c_\epsilon n^{-(s-\alpha)-\epsilon}$ for all sufficiently large $n$.
\end{theorem}
\begin{proof}
The omitted absolute expectation is at most
\[
 C_s\sum_{j>n}j^{-s}\sum_i p_i(1-p_i)^j
 \le C_{s,\alpha}M\sum_{j>n}j^{-s+\alpha-1},
\]
using $\sup_x x^{1-\alpha}e^{-jx}\le C_\alpha j^{\alpha-1}$. Lemma~\ref{cost} still applies. For the converse use one scale $t=n^{-1-\delta}$ and $m=\lfloor c t^{-\alpha}\rfloor$ pairs, for fixed small $c>0$. Take $\delta(s-\alpha)<\epsilon$. The proof of Lemma~\ref{couple} bounds the difference of the two output means by $2B^{1/q}[m((n+1)t)^{k+1}]^\theta$, which is $o(mt^s)$ for sufficiently large fixed $k$. At least one prior mean bias has magnitude at least $c_{s,k}mt^s/3$ for large $n$.
\end{proof}

\section{Unbiasedness without first-order loss}

The one-symbol rule resolves feasibility. For precision at a large sample size, retain the count histogram of a leading block and correct only its bias. The entropy part of the leading block is the estimator of Zhang \cite{Z}. Write $\phi_s(x)=x^s$ for $s\ne1$ and $\phi_1(x)=-x\log x$. Put $\psi_s(i)=\phi_s'(p_i)$ on the support.

\begin{theorem}\label{efficient}
Suppose $\sum_i p_i^\alpha<\infty$ and $s-\alpha\ge1/2$, with $s$ as in Theorem~\ref{threshold}. For each $n\ge2$ there is an unbiased estimator $Z_n$ using $T_n$ observations with
\[
 \E_p T_n=n+o(n),\quad
 Z_n-F_s(p)=\frac1n\sum_{j=1}^n
   (\psi_s(X_j)-\E_p\psi_s(X_j))+o_{L^2(p)}(n^{-1/2}).
\]
Uniformly on $\mathcal P_\alpha(M)$ the expected cost is $O(n)$ and the variance is $O(1/n)$. The estimator uses $O(n)$ expected arithmetic operations with constant-time count updates.
\end{theorem}

In particular $n\Var Z_n\to\Var_p\psi_s(X)$, with a centered normal limit on the $\sqrt n$ scale, including the degenerate case. This variance is the information bound for the unrestricted tangent space. Indeed bounded mean-zero scores $h$ yield paths $p_i(1+t h_i)$ with derivative $\E_p h\psi_s$ and information $\E_p h^2$. The supremum of the squared derivative divided by information is the variance by truncation. The paths stay in the summability class with a finite, possibly enlarged, moment cap.

\begin{proof}
Let $N_i$ denote the first $n$ counts. For $1\le d\le n$ set
\[
 R_n(d)=
 \begin{cases}
 \sum_{a=d}^{n-1}1/a,& s=1,\\
 \prod_{a=d}^{n-1}(1+(1-s)/a),&s\ne1 .
 \end{cases}
\]
Use $U_n=\sum_{N_i>0}(N_i/n)R_n(N_i)$. Its expectation is
$\sum_i p_i\sum_{j=0}^{n-1} b_j(1-p_i)^j$. Indeed, given counts and a uniformly chosen initial observation of count $d$, the chance of no repetition in $j$ subsequent positions under random permutation is
$\binom{n-d}j/\binom{n-1}j$. Summing against $b_j$ gives $R_n(d)$. For powers this is the terminating Vandermonde identity
$\sum_{j=0}^m(-1)^j\binom mj(a)_j/(b)_j=(b-a)_m/(b)_m$
with rising factorials, $m=n-d,a=1-s,b=1-n$. The identity follows by integrating the binomial expansion against a beta density for $b>a>0$, then clearing denominators. Negative differentiation at $s=1$ gives entropy.

For one independent correction draw a fresh letter, wait for a match at $G$, and set an independent horizon $L$ with survival
$\min(1,(n/j)^\beta)$ at step $j\ge1$, $\beta=s-1/2\ge\alpha$.
Use $D=\min(G,L)$ further draws and return
\[
 C=\sum_{n\le j\le L,\ j<G} (j/n)^\beta b_j .
\]
The expected correction is the omitted tail by absolute integrability. Take $Z_n$ to be $U_n$ plus the average of $\lceil n^{1-\alpha}\rceil$ independent copies of $C$, all independent of the leading block. For initial mass $x$,
\[
 \E[D\mid x]\le n^\alpha\sum_{j\ge1}j^{-\alpha}(1-x)^{j-1}
 \le c_\alpha n^\alpha x^{\alpha-1}.
\]
It is also bounded by $1/x$. Thus $\E D=o(n^\alpha)$ by dominated convergence, and $O(Mn^\alpha)$ uniformly. Since $|C|\le c_s n^{-\beta}\sqrt D$, the average has variance $o(n^{2\alpha-2\beta-1})$ with the corresponding uniform big-oh bound. Tabulating $R_n$ backwards and obtaining $b_n$ once by recursion gives the asserted cost.

It remains to control the centered leading block. Set $g(d)=dR_n(d)$, $g(0)=0$, and $D_n(k)=g(k+1)-g(k)$. For $k\ge1$ the difference equals $sR_n(k+1)$ for powers and $R_n(k+1)-1$ for entropy. At zero it equals $R_n(1)$. If $K\sim\operatorname{Bin}(n-1,x)$, then
\[
 \E |D_n(K)-\phi_s'(x)|^2\longrightarrow0\quad (x>0).
\]
Indeed on $K\ge nx/2$ use $K/n\to x$ in probability and compare the harmonic sum with its integral, taking logarithms of the product for large indices. The omitted event has exponentially small probability and the differences grow at most polynomially in $n$. For $s<1$,
$|D_n(k)|\le c_s(n/(k+1))^{1-s}$ by the product bound. For $s>1$ the product is bounded by a constant depending only on $s$. For entropy the bound is $1+\log(n/(k+1))+1$. Using $\E[n/(K+1)]\le1/x$ and concavity, the displayed mean square is at most $c_s x^{-2(1-s)}$ if $s<1$, a constant for $s>1$, and $c_\alpha x^{-(1-\alpha)/2}$ for entropy. Since $2s-1\ge2\alpha$ these bounds are integrable against the initial-letter law, uniformly under the cap.

Replace one observation by an independent copy in $U_n-n^{-1}\sum_j\psi_s(X_j)$. Its change times $n$ is the difference of two such errors, each computed from the other $n-1$ counts. The Efron--Stein inequality bounds the variance by $2/n$ times the mean square averaged over the initial letter. This is $o(1/n)$ pointwise and $O(1/n)$ uniformly. Adding the independent corrections finishes the proof.
\end{proof}

\begin{corollary}\label{automatic}
The efficient estimator can be chosen using $s$ alone, without a tail parameter. For nonintegral $s>3/2$ it works for every countable law, and for $s=3/2$ for every law of finite Shannon entropy.
\end{corollary}
\begin{proof}
If $s<3/2$ set $\alpha=s-1/2$ in the construction, using monotonicity of the power sums. Otherwise take just one correction. For $\beta>1$ its expected cost divided by $n$ tends to zero by dominated convergence, since conditionally it is bounded by $1+1/(\beta-1)$ by tail summation and also by $1/(nx)$. At $\beta=1$ use the integrable bound $\sum_{j\ge1}(1-x)^{j-1}/j\le1+\log(1/x)$. The output second moment is then $o(n^{1-2\beta})$. The leading-block differences are uniformly bounded for $s>1$, so their proof requires no tail condition.
\end{proof}

\begin{corollary}\label{joint}
If the joint mass function of $(X,Y)$ has summable square roots, there are jointly unbiased estimators of both marginal entropies, joint entropy, mutual information and conditional entropies with expected total cost $n+o(n)$ and limiting covariance on the $\sqrt n$ scale equal to the covariance of their influence functions. For mutual information the influence function is the centered value of $\log(p_{XY}/(p_Xp_Y))$ at the observed pair.
\end{corollary}
\begin{proof}
Share the first block and use separate correction streams for the three entropies. Marginalization preserves the summability assumption. Take linear combinations in Theorem~\ref{efficient} and use the multivariate central limit theorem.
\end{proof}

\end{document}